\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,tikz}
\definecolor{Ink}{HTML}{1B3143}
\definecolor{Ocean}{HTML}{00686A}
\usepackage[colorlinks=true,linkcolor=blue!60!black,
  citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\PaperTitle}{The cost of changing a maximum-weight independent set near mean degree 2e}
\title[Changing an independent set near mean degree $2e$]{The cost of changing a maximum-weight\\
 independent set near mean degree $2e$}
\author{Jack Kenter}
\address{Independent Researcher}
\email{jackkenter.research@gmail.com}
\urladdr{https://orcid.org/0009-0006-9524-3903}
\date{January 1, 2027. Version 1. Preprint. Not peer reviewed.}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={Jack Kenter},
 pdfsubject={The cost of changing a maximum-weight independent set near the critical mean degree.},
 pdfkeywords={independent sets, random graphs, near-optimal solutions, branching processes}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\cost}{\mathcal B}
\newcommand{\as}{\asymp}
\begin{document}
\begin{abstract}
How much weight must we give up to change at least a fraction $d$
of the membership decisions in a maximum-weight independent set?
On $n$ vertices, draw each edge with probability $(2e-\varepsilon)/n$
and give each vertex a mean-one exponential weight, all draws
independent. With high probability the least loss per vertex has
order $d^2(\varepsilon+\sqrt d)$. The bounds hold for each
sufficiently small fixed $d>0$ as $n$ tends to infinity, with common
constants for $0\le\varepsilon\le1$. The cost is quadratic in $d$
for fixed $\varepsilon>0$ and has order $d^{5/2}$ at $\varepsilon=0$.
To explain the transition at $\varepsilon\as\sqrt d$, we count how
many decisions change together when one vertex is forced in or out.
We then vary the edges between rejected vertices to control which
of these changes can coexist. We also give bounds for unequal edge
probabilities.
\end{abstract}
\maketitle

\section{How expensive is a different choice?}

Choose projects of maximum total value. An edge forbids taking both
endpoints, so a feasible portfolio is an \emph{independent set}.
With just the solid edges below, the best portfolio takes the two
filled circles, each worth 7. Replacing either one by its two neighbors
costs one unit and changes three decisions: one exit and two entries.
\begin{center}
\begin{tikzpicture}[x=1.26cm,y=1cm,project/.style={circle,draw=Ink,thick,
  minimum size=6.8mm,inner sep=0pt,font=\small\bfseries},
  inplan/.style={project,fill=Ocean,draw=Ocean,text=white}]
 \draw[Ink,thick] (0,0)--(2,0) (3.5,0)--(5.5,0);
 \draw[Ink,thick,dashed] (2,0)--(3.5,0);
 \foreach \x in {0,2,3.5,5.5} \node[project,fill=white] at (\x,0) {3};
 \foreach \x in {1,4.5} \node[inplan] at (\x,0) {7};
\end{tikzpicture}
\end{center}
\noindent
Add the dashed edge. The optimum and each individual switch are
unchanged, but the two switches can no longer be made together.

Now suppose we must change at least a fraction $d$ of all $n$
decisions. We choose \emph{which} ones. How little value can we lose?

Give the vertices independent rate-one exponential weights $W_i$,
independent of the edges. Write $W(I)=\sum_{i\in I}W_i$ and let $A$
be the almost surely unique independent set of maximum weight.
The least loss per vertex is
\[
 \cost_n(d)=\frac1n\min_{\substack{I\ \mathrm{independent}\\
                 |I\triangle A|\ge\lceil nd\rceil}}
                       \{W(A)-W(I)\},
\]
where $I\triangle A$ consists of all entries and exits, and an
empty minimum is infinite.

\begin{theorem}\label{main}
Let each pair be an edge independently with probability $(2e-\eps)/n$.
There are absolute $a,b,d_0>0$ such that for every fixed $0<d\le d_0$,
\[
 \lim_{n\to\infty}\inf_{0\le\eps\le1}
 \PP\{a d^2(\eps+\sqrt d)\le\cost_n(d)\le b d^2(\eps+\sqrt d)\}=1.
\]
\end{theorem}

Each project has about $2e-\eps$ conflicts on average. Why is
$2e\approx5.44$ special? Compare the best portfolios with one
project required and with it forbidden. At $2e$ the resulting
chain of changes in the limiting model still ends almost surely,
but its mean size becomes infinite.

The two terms in the cost bound balance when $\eps\as\sqrt d$.
Here $\as$ means equality up to positive constant factors.
When $\eps\gg\sqrt d$, for example at $\eps=d^{1/4}$, the first
term dominates and the cost has order $d^{9/4}$. We may vary
$\eps$ with $n$ at fixed $d$. The theorem gives no leading constant
and does not cover $d$ shrinking with $n$.

\subsection{Which features of the network matter?}
Let edges be independent with deterministic symmetric probabilities
$p_{ij}$, zero on the diagonal. For fixed $D<\infty$ assume
\begin{equation}\label{row}
 p_{ij}\le D/n,\qquad
 \max_i\left|\sum_jp_{ij}-c_n\right|=o(1),\qquad
 \sqrt e\le c_n\le 2e .
\end{equation}
The lower endpoint $\sqrt e$ merely keeps the tree parameter
$\lambda$ in $[1/2,1]$; it is not a second transition.
For the lower bound we also require, for some $\kappa>0$ and
uniformly over all vertex sets $U$,
\begin{equation}\label{mix}
 \sum_{i<j:\,i,j\in U}p_{ij}
             \ge \kappa |U|^2/n-o(n).
\end{equation}
This tests expected internal edges before the graph is drawn.
Two equal blocks with probability $2c_n/n$ within blocks and zero
between satisfy both conditions: the sum of squared block counts
in $U$ is at least $|U|^2/2$. Interchanging within and between
preserves \eqref{row} but violates \eqref{mix} on either block.

\begin{theorem}\label{general}
Under \eqref{row}, for each sufficiently small fixed $d>0$,
with probability tending to one,
\[
 \cost_n(d)\le b d^2(2e-c_n+\sqrt d).
\]
With \eqref{mix} as well, $\cost_n(d)\ge a d^2(2e-c_n+\sqrt d)$
with probability tending to one. The positive constants and range of
$d$ depend only on $D$ for the upper bound and on $D,\kappa$ for the lower.
\end{theorem}
For $p_{ij}=c_n/n$ off the diagonal one may take $D=2e$ and
$\kappa=1/2$. This gives Theorem~\ref{main}, since failure of
uniformity would yield a violating sequence $\eps_n$.

\subsection{Prior work}
Aldous and Percus \cite{AP} asked how the cost of near-optimal
solutions scales with their distance from the optimum. Aldous,
Bordenave and Lelarge \cite[Theorem~2 and p.~2398]{ABL} obtained
quadratic order for the limiting expected loss in a model on a line.
They linked this power to changes of bounded size
\cite[p.~2383]{ABL} and proved quadratic order in expectation
for two spanning-tree models \cite[Theorem~2]{MST}. We use their
device of rewarding disagreement with the optimum. At $2e$ the
limiting chain size in Lemma~\ref{cut} has infinite mean.

For the homogeneous graph, Gamarnik, Nowicki and \'Swirszcz
\cite[Theorem~3(2), \S5.2]{GNS} evaluated the unconstrained optimum
through mean degree $2e$. This is the threshold for uniqueness
in the two-step tree recursion, which we derive again below.
Sanghavi and Shah \cite[Theorem~1.1]{SS} showed that the edge-based
linear programming relaxation is integral at a uniform random vertex
with probability tending to one in this range. We ask what it costs
to change decisions \emph{on the same instance}.

The companion manuscript~\cite{Groups} fixes the limiting degree
at $2e$ and varies where edges fall. It uses the upper bound of
Theorem~\ref{general} and the tree law of Lemma~\ref{cut}.
No result from that manuscript is needed here.

\subsection{Why the scale changes}
In the drawing, one close comparison, 7 against $3+3$, decides
three memberships. A closer tie would make the same three changes
cheaper. In a large sparse graph, the neighborhood of a typical
vertex looks like a branching tree. Compare the two optima obtained
by requiring and forbidding that vertex. Let $S$ be the limiting
number of decisions on which they differ.

Section~3 gives a simple way to count them. If $c_n\to c$, write
$c=2\lambda e^\lambda$. The law of $S$ is the law of the total
size of a branching process: the first vertex has on average
$2\lambda$ children and each later vertex has on average $\lambda$.
At $c=2e$ each generation after the first replaces itself in
expectation. To measure the effect of large changes, count at most
$L$ decisions in any one comparison. Section~3 shows that
\[
 M(L):=\E\min(S,L)\as\min\{\sqrt L,(2e-c)^{-1}\},\qquad L\ge1,
\]
where $1/0=\infty$. Thus at $2e$ the capped mean grows like
$\sqrt L$, whereas below $2e$ it eventually levels off.

One near tie can now account for many changes. The dashed edge
shows why we cannot simply add the changes from different ties.
Instead, offer a bonus for every changed decision and optimize
the whole portfolio again. The bonus is a device for finding
alternatives; we measure loss using the original weights.

Why cap the count at $L$ of order $1/d$? Consider a switch on
$k$ projects and $dn$ new projects elsewhere. If we fix both sets
before inspecting the links between them, \eqref{row} bounds the
expected number of conflicts across them by $kdn\cdot D/n=Dkd$.
This becomes small for $k\ll1/d$. Sections~3 and~4 explain how
to leave these links unexamined until the outside plan is chosen.

Under \eqref{row} and \eqref{mix}, Sections~4 and~5 give the bonus
scale $1/(LM(L))$. At a small multiple of this scale, any portfolio
meeting the quota loses at least half its bonus in value. A suitable
bonus on the same scale yields a portfolio that meets the quota,
changes a fraction of order $d$ and loses no more than its bonus.
Thus the loss scale per vertex is
\[
  \underbrace{d}_{\text{fraction changed}}
  \ \times\ \underbrace{\frac{d}{M(1/d)}}_{\text{bonus per change}}
  \ =\ \frac{d^2}{M(1/d)}
  \ \as\ d^2(2e-c+\sqrt d).
\]

\section{Two ways to price interference}\label{experiments}

Pay $s\ge0$ for each change from $A$. To bound the net gain from
this bonus we run two experiments. Each varies only conflicts
between vertices outside $A$, which we call \emph{losers}.
\begin{itemize}[leftmargin=*]
\item \emph{Restore (lower bound).} Retain each edge between losers
with probability $t$, keeping all other edges. At $t=1$ we recover
the original graph. Here we assume \eqref{row} and \eqref{mix}.
\item \emph{Add (upper bound).} Keep every edge. Propose an extra
edge on each pair with probability $1/n$ and enforce it only between
losers, with probability $t$. Every feasible set remains legal in
the original graph. Here we assume only \eqref{row}.
\end{itemize}
Use independent proposals and retention marks, with $0\le t\le1$.
In either experiment a plan's profit is its bonus less its loss
relative to $A$. Write the largest profit per vertex and its mean as
\[
 Z(s,t)=\frac1n\max_{I\ \mathrm{feasible}}
   \{W(I)-W(A)+s|I\triangle A|\},\qquad P_n(s,t)=\E Z(s,t).
\]
Write $J$ for a maximizer, $q_n=\E|J\triangle A|/n$, and $a_n,r_n$
for the expected fractions of entrants $J\setminus A$ and removals
$A\setminus J$, respectively, so $q_n=a_n+r_n$.
When deleting a bounded number of specified vertices, recompute $A$
on the induced base graph, keeping the probabilities and divisor $n$.
At fixed parameters ties have probability zero by continuity and
finitely many comparisons. Below, $C$ denotes a positive constant
that may change and depends only on $D$ and, in restoration, $\kappa$.

\begin{lemma}\label{local}
Along a subsequence with $c_n\to c$, define $\lambda$ by $c=2\lambda e^\lambda$,
so $1/2\le\lambda\le1$. Put $\rho=e^{-\lambda}$.
Uniformly over vertices the probability of original membership
tends to $\rho$, and the covariance of any two distinct membership
bits tends to zero uniformly. These conclusions hold after any
bounded number of specified deletions.
In either experiment
\begin{equation}\label{bounds}
 0\le P_n(s,t)\le s q_n(s,t)+o(1),\qquad
 s q_n(s,t)\le P_n(2s,t).
\end{equation}
Along a further subsequence $P_n$ converges locally uniformly to
a Lipschitz limit on each compact price rectangle, denoted by $P$.
The same limit holds uniformly over deletion sets of any fixed
bounded size. At fixed $s,t$, $Z(s,t)-P_n(s,t)\to0$ in probability.
\end{lemma}

\begin{proof}
\emph{Local certificates.}
For any one or two specified distinct roots the fixed-radius
neighborhoods converge to independent Poisson($c$) trees, uniformly
in their labels. Indeed, stop exploration after $K$ vertices.
The probability of a collision or an extra internal edge is
$O(DK^2/n)$. Each fresh offspring count is a sum of independent
Bernoulli variables with sum of squared probabilities $O(D^2/n)$
and mean $c+o(1)$ uniformly at fixed $K$. Coupling each Bernoulli
to a Poisson variable of the same mean costs at most a constant
times its squared probability. Domination by branching with
$\mathrm{Bin}(n,D/n)$ offspring gives bounded moments at fixed
radius, allowing removal of the cap. Deletions do not affect these
estimates away from the deleted labels.

In a tree, suppose a vertex's parent is absent. How much can
we gain by lifting a ban on the vertex? Choosing it earns its weight
$W$ but excludes its children. If $B_i$ are the corresponding gains
at those children, the gain here is $(W-\sum B_i)_+$.
At distance $R$ from the root start with $[0,W]$ to allow any
exterior conditions. Closer in, apply the decreasing update to
opposite endpoints; a vertex without children gets $[W,W]$.
At the root, membership depends on the sign before taking the
positive part.
On the limiting tree these intervals nest. Each updated endpoint
is zero or, conditional on positivity, rate-one exponential by
memorylessness. If a child endpoint is positive with probability
$v$, then $\E e^{-B_i}=1-v/2$, so the parent probability is
$f(v)=\exp(-cv/2)$. Each endpoint thus iterates $f\circ f$ every
two steps. Its derivative
$(c/2)^2 f(x)e^{-cf(x)/2}\le c/(2e)\le1$ equals one at most at
one point. Integration gives strict contraction of every nontrivial
interval, including at $c=2e$. Both limiting probabilities are
therefore $\rho=f(\rho)$. Ordered limiting gains of equal law agree,
and the root sign has no tie by its independent weight. Thus a ball
certifies membership with probability tending to one as its radius
grows after $n$. This proves both membership assertions.

\emph{Profit bounds.}
The same certificates survive \emph{any} deletion of edges between
losers. At such an internal edge the original parent and child
were absent. Fix the original exterior. The child's gain must
have been zero: a positive gain would have improved $A$. Hence
its old interval contains zero. At the first deleted edge on each
branch substitute zero for the child input. Induction keeps the
other messages inside their old intervals even if the exterior
changes. Thus the new unpriced optimum differs from $A$ on $o(n)$
vertices in mean and gains $o(n)$ in mean by Cauchy--Schwarz.
Addition cannot improve on $A$ at all. Comparing $J$ with the
unpriced optimum and then testing it at $2s$ gives \eqref{bounds}.

The mean profits are 1-Lipschitz in $s$. Couple retentions by
uniform marks. A changed edge costs at most $W_i+s$ by deleting an
endpoint $i$; summing over all base edges or all proposals gives a
uniform Lipschitz bound in $t$ on bounded price intervals. Compactness
and a diagonal subsequence give $P$. Under bounded deletions only
$o(n)$ old bits change in mean: couple the original balls and then
increase the radius. Removing the deleted vertices costs at most
their total weight plus $s$ per vertex in the rewarded maximum.
Changing reference labels on a set $B$ alters the rewards by at
most $s|B|$ and can be made feasible in either direction by dropping
all of $B$, costing at most $\sum_{i\in B}(W_i+s)$. The unpriced
baseline changes by at most the deleted weight. Cauchy--Schwarz
now gives the same limit uniformly.

\emph{Concentration.}
Approximate reference labels by radius-$R$ certificates,
defaulting to zero on failure. In the objective write the baseline
as the true unpriced optimum value, using approximate labels only
for rewards and edge decisions. By the preceding bound the normalized
mean absolute error vanishes as $R$ grows after size. At fixed $R$
the unnormalized approximation has variance $O_{R,s}(n)$ by the
Efron--Stein inequality. In detail, group each
pair's edge, proposal and retention randomness into one variable.
Resampling a weight changes the two optimum values directly by at
most twice the absolute weight change. A pair replacement matters
only if an edge or proposal is present in one copy, of probability
$O(1/n)$, and the direct cost is at most $2W_i+s$. Changed labels
are confined to the radius-$R$ balls of the affected vertices in
the union graph. Conditional on the distinguished pair being present
these balls still have bounded second moments by the exploration
bound with one forced edge. The sum of their weights plus $2s$ per
vertex has bounded second moment too, using balls determined by edges
alone. Thus the summed squared costs are $O_{R,s}(n)$ over vertices
and pairs. Divide by $n^2$, then let $R$ increase.
\end{proof}

\section{The tree of decisions affected by one vertex}

Fix a root $o$, a set $K$ of $k$ vertices containing it and a tree
on $K$ rooted at $o$. To identify the effect of forcing $o$, first
solve the graph $H$ outside $K$, obtaining $A_H$. Consider the
following event, independent of $W_o$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item the graph induced by $K$ is precisely the tree and no original
edge joins $K$ to the outside optimum $A_H$;
\item all nonroot differences $z_i=W_i-\sum_{j\text{ child of }i}z_j$
are positive. Put $T=\sum_{j\text{ child of }o}z_j$.
\end{enumerate}
The two optima with the root prescribed in and out alternate on
the tree and use $A_H$ outside. Indeed they attain the upper bound
from forgetting cross edges. They differ exactly on $K$, with value
difference $W_o-T$. Thus the events for a given root are disjoint
up to null sets. The reference outside equals $A_H$, the experiment
there agrees with the one run on $H$, and each tree edge survives
since it meets $A$. Extra proposals inside $K$ can be excluded at cost
$O(k^2/n)$ in conditional probability.

We need both the size of a change and the chance that it costs
very little. The two choices tie at $W_o=T$. Given everything
except $W_o$, the probability that $0<W_o-T<x$ is
$e^{-T}(1-e^{-x})$ for $x>0$. This explains the second weighting
below.

\begin{lemma}\label{cut}
Along any subsequence with $c_n\to c=2\lambda e^\lambda$,
fix $o$ and $k$. Take the union over all $k$-sets $K$ containing
$o$ and all trees on $K$. Its probability and its $e^{-T}$-weighted
mass converge, respectively, to
\[
 u_k=\frac{2\lambda^{k-1} e^{-\lambda(k+1)}(k+1)^{k-2}}{(k-1)!},
 \qquad
 v_k=\frac{\lambda^{k-1} e^{-\lambda(k+1)}k^{k-2}}{(k-1)!}.
\]
The $u_k$ sum to one. Under the tilt by $e^{-T}$ at size $k$,
the limiting tree after uniform relabeling off the root is uniform
among labeled trees, with independent rate-two exponential nonroot
differences. The limits are uniform in the root and under bounded
specified deletions.
\end{lemma}
\begin{proof}
Given $H$ and its weights, the probability of avoiding $A_H$ is
$\prod_{i\in K,j\in A_H}(1-p_{ij})$. Its negative logarithm is
$\sum_{i\in K,j\in A_H}p_{ij}+O_k(1/n)$. By Lemma~\ref{local} this
sum has mean $kc\rho+o(1)$ and variance $o(1)$ uniformly: diagonal
terms cost $O_k(1/n)$ and off-diagonal covariances are uniformly
$o(1)$ with bounded total coefficient. Thus we may replace the
avoidance probability by $e^{-2\lambda k}$ in $L^1$, even when
multiplied by a bounded exterior observable. Conditional on the
exterior and avoidance, edges to the remaining outside vertices
still have their original independent laws.

Label the abstract tree by $1,\ldots,k$ with root 1. For each
tree sum the products of its edge probabilities over injective
placements of the remaining labels. The answer is $c^{k-1}+o(1)$:
in parent-first order each new choice has total weight $c+o(1)$
uniformly after excluding used labels. The missing internal edges
give a factor $1+o(1)$. Divide by $(k-1)!$ for the labeling.
All errors above can be summed because the total placement weight
is bounded for fixed $k$.

The triangular change from weights to differences has unit Jacobian.
Their original weight sum off the root is $2\sum_{i\ne o}z_i-T$.
Integration gives $2^{b-(k-1)}$ for $b$ children of the root, or
$2^{-(k-1)}$ after the tilt. In the latter case the normalized
differences have the asserted product law. For $k\ge2$ the Pr\"ufer
word gives $\sum 2^b=2(k+1)^{k-2}$ and $\sum 1=k^{k-2}$.
Substitution gives the formulas, also valid at $k=1$ by direct
avoidance.

To identify the size law, let $B=x\exp(\lambda(B-1))$ be the
total progeny generating function for Poisson($\lambda$) offspring.
Give only the root Poisson($2\lambda$) offspring instead. The new
generating function $x\exp(2\lambda(B-1))$ has coefficient
$e^{-2\lambda}=u_1$ at $x$ and, by inversion, coefficient at
$x^k$ for $k\ge2$ equal to
\[
 \frac{2\lambda}{k-1}[z^{k-2}]\exp((k+1)\lambda(z-1))=u_k.
\]
Extinction is certain since $y=\exp(\lambda(y-1))$ has no solution
in $[0,1)$ for $\lambda\le1$. Thus the fixed-size events exhaust the
limiting mass. For bounded observables we may sum to a fixed cutoff,
let $n$ tend to infinity and then raise the cutoff.
\end{proof}

In Section~5 we will need a near tie at the root to survive small
weight changes farther down the tree. A change can propagate along
the path to the root, which is why we also estimate depths.

\begin{lemma}\label{scale}
Let $S$ have law $u_k$, $\eta=1-\lambda$, $M(x)=\E\min(S,x)$ and
$D_k$ be the mean sum of depths under the tilted tree law at size $k$.
Uniformly for $m\ge1$ and $1/2\le\lambda\le1$,
\begin{align}
 M(m)&\as \sum_{k\le m}k v_k\as \min(\sqrt m,1/\eta),\label{size}\\
 \sum_{k\le m} k v_k D_k &\le C m M(m)\sum_{k\le m} k v_k.\label{depth}
\end{align}
Use $1/0=\infty$.
\end{lemma}
\begin{proof}
Stirling's bounds and Lemma~\ref{cut} give
\[
 u_k\as v_k\as k^{-3/2}\exp[-k(\lambda-1-\log\lambda)],
 \qquad \lambda-1-\log\lambda\as\eta^2
\]
with the exponent zero at $\eta=0$. Put $b=\min(m,\eta^{-2})$.
Summing through $b$ gives the lower bound of order $\sqrt b$.
For $M(m)$ use the untapered $k^{-3/2}$ bound split at $m$, and
also the full mean $1+2\lambda/(1-\lambda)$ when $\lambda<1$.
This proves \eqref{size}.

For the depth bound one can avoid distances in conditioned trees.
The tilted masses $v_k$ are $\rho$ times the total progeny law of
a Poisson($\lambda$) branching tree (by the same inversion).
Conditional on size, this tree after uniform labeling away from
the root and forgetting child order has the required uniform law:
the child-order counts $\prod_i b_i!$ cancel the Poisson factorials
for offspring counts $b_i$.

The following observation applies to any almost surely finite
branching tree with iid offspring. Write $N$ for its size,
$N_i$ for subtree sizes and $M_0(m)=\E\min(N,m)$. For integer $m$,
\begin{equation}\label{preorder}
 \E\left[\1_{\{N\le m\}}\sum_i N_i\right]\le M_0(m)^2 .
\end{equation}
Explore in preorder, revealing each visited vertex's children only
on arrival. Just before visit $j$ we know whether it occurs. If it
does, its subtree has the original law. Sum the truncated subtree
sizes over the first $m$ visits: the expectation is
$M_0(m)\sum_{j\le m}\PP(N\ge j)=M_0(m)^2$. On $N\le m$ nothing
was lost. Now the sum of depths equals the sum of nonroot subtree
sizes by counting ancestors. Thus the left side of \eqref{depth}
is at most $\rho m M_0(\lfloor m\rfloor)^2$, as required by
$u_k\as v_k$ and \eqref{size}.
\end{proof}

\section{The price of incompatible changes}

In the opening example, pay $s=1/2$ per change. Each switch earns
$3s-1=1/2$ net. The dashed edge reduces the best total profit
from 1 to $1/2$. We charge exactly such drops to new conflicts.

Work along a subsequence from Lemma~\ref{local}. For $s>0$ put
$Q(s,t)=P(s,t)/s$ and let $\Psi(x)=\E\min(1,xS)$ for $x\ge0$.
Then $0\le Q\le1$ and $\Psi(x)=xM(1/x)$ for $x>0$.
Let $b_i$ be the drop in \emph{total} rewarded value on banning
$i$, holding labels and constraints fixed. Given a threshold $h$,
call an entrant weak if $b_i\le h$ and strong otherwise. Write
$w_n$ for the expected fraction of weak entrants and $x_n=a_n-w_n$
for that of strong ones.

\begin{lemma}\label{weak}
For fixed $0<s\le h\le1$ and $0\le t\le1$, also uniformly over
bounded specified deletions,
\[
 \limsup_n w_n\le C h\{\Psi(s/h)+\Psi(Q(2s,t))\}.
\]
\end{lemma}
\begin{proof}
On the size-$k$ event of Lemma~\ref{cut}, entry requires $W_o<T$.
Fix everything except $W_o$. On this interval the labels, enforced
edges and rewards are fixed. The best value with the root minus
that without it has slope one in $W_o$. Weak entry thus occupies
length at most $h$. We integrate with the original density bounded
by one, \emph{without} conditioning on entry.

Let $J_H$ be the rewarded outside winner. Call an original edge
or proposal from $K$ to $J_H\setminus A_H$ a \emph{hit}. Without
a hit we can combine $J_H$ with the original interior: original
edges to $A_H$ are excluded and proposals to original winners
are never enforced. An entering
competitor cannot improve on $J_H$ outside. Inside, it loses at
least $T-W_o$ in weight and earns at most $sk$ in rewards. Hence
entry requires $T-sk<W_o<T$ and weak entry occupies length at
most $\min(h,sk)$.

Conditional on the exterior and avoidance, the chance of a hit is
at most $\min(1,(D+1)k|J_H\setminus A_H|/n)$. Replace the avoidance
factor as in Lemma~\ref{cut}. We can now average over the original
law of the exterior. By \eqref{bounds} on the graph with $K$ deleted,
$\E|J_H\setminus A_H|/n$ is at most the mean profit per vertex
at $2s$ divided by $s$, which tends to $2Q(2s,t)$.
Applying concavity to the hit bound, summing at a fixed size cutoff
and then raising the cutoff bounds the limsup by
\[
 \sum_{k\ge1}u_k\{\min(h,sk)+h\min(1,2(D+1)kQ(2s,t))\}.
\]
Since $\Psi(ax)\le\max(1,a)\Psi(x)$ this proves the claim.
\end{proof}

\begin{lemma}\label{charge}
For fixed $0<s\le h\le1$ and almost every $0<t<1$,
\begin{equation}\label{chargeeq}
 -\partial_t P(s,t)\ge c_1 h
 \left[Q(s,t)-C_0 h\{\Psi(s/h)+\Psi(Q(2s,t))\}\right]_+^2 .
\end{equation}
\end{lemma}
\begin{proof}
First we show that
\begin{equation}\label{insert}
 -\partial_t P_n(s,t)\ge c_2 h x_n^2-o(1).
\end{equation}
Differentiate the finite polynomial in the retention probability.
For each eligible pair the contribution to $-\partial_t P_n$
is the expected drop when its mark is switched from off to on,
divided by $n$. With the edge enforced we must omit at least one
endpoint, so the drop is $\min(b_i,b_j)$ computed with the mark
off. All sums are integrable.

The entrants depend on the graph. To avoid treating them as a
random sample, compare two graphs that differ only at $ij$.
In restoration, fix the weights, all other edges and their marks.
If $i,j$ both lose with $ij$ absent, inserting $ij$ preserves $A$
and every other eligibility decision. With its mark off, the
inserted edge imposes no constraint, so even the rewarded problem
and both drops $b_i,b_j$ are unchanged.

This case contributes with probability $p_{ij}$ in the derivative.
To sum the same drop over graphs with $ij$ absent, whose conditional
probability is $1-p_{ij}$, multiply by $p_{ij}/(1-p_{ij})$.
We need no converse: discarding all other nonnegative contributions
gives the lower bound
\[
 \frac1n\E\sum_{\substack{i<j,\ ij\notin G\\i,j\notin A}}
                \frac{p_{ij}}{1-p_{ij}}\min(b_i,b_j).
\]
For addition, use absent proposals instead, with odds $1/(n-1)$;
proposals never determine $A$.

Let $U$ be the strong entrants in the realized optimum. For each
pair in $U$ the drop is at least $h$. Before omitting present pairs,
the sum of odds over $U$ is at least $\kappa |U|^2/n-o(n)$ in
restoration, by \eqref{mix}, and equals $\binom{|U|}{2}/(n-1)$ in
addition. Omitting present pairs reduces the sum by $O(1)$ in
expectation: the entire graph has $O(n)$ expected edges or proposals,
each with odds $O(1/n)$. Thus the estimate applies to the
selected $U$: \eqref{mix} holds for \emph{every} set, and the
omission bound does not depend on $U$. Now
$\E|U|^2\ge n^2 x_n^2$ proves \eqref{insert}.

To include removals, we turn a removal into an entry on the same
labels. This avoids assuming the rewarded optimum is stable under
vertex deletion. Let $E_v$ denote isolation of $v$ with no proposals
at $v$ (ignore proposals in restoration). For $R_i=\{i\in A\setminus J\}$,
\begin{equation}\label{leaf}
 a_n\ge \frac{c_3}{n}\sum_i\E\left[\1_{R_i}\sum_{v\ne i}p_{vi}\1_{E_v}\right]
      \ge c_4 r_n-o(1).
\end{equation}
On $E_v$, $R_i$ for $i\ne v$ is determined on the graph without $v$.
Replace isolation by a single original edge to $i$ and no proposals
at $v$. The probability ratio is $p_{vi}/(1-p_{vi})\ge p_{vi}$.
Give the leaf weight $0<y<1$ and increase $W_i$ by $y$.
The map $(W_i,y)\mapsto(W_i+y,y)$ has unit Jacobian; relative to
the graph without $v$ the density factor is $e^{-2y}\dd y$.
Unpriced, both choices gain $y$: either take $i$ or take the leaf.
Thus on $R_i$ the old optimum persists, the leaf is a loser and the
edge survives. With rewards, excluding $i$ gains $y+s$ by taking
the leaf, versus $y$ for including $i$. Hence the leaf enters.
Integrate in $y$ and sum over the disjoint choices of sole neighbor
for each $v$. This proves the first inequality.

For the second, $\PP(E_v)$ is bounded below uniformly by \eqref{row}.
Two isolation events share only their mutual pair, so their
covariance is $O(1/n)$. The weighted sum inside \eqref{leaf} has
mean bounded below by a positive constant and variance $O(1/n)$,
uniformly in $i$. Its mean absolute deviation is $o(1)$ even when
multiplied by $\1_{R_i}$. No independence from selection is needed.

Consequently $x_n\ge c_5 q_n-w_n-o(1)$ with $c_5=c_4/(1+c_4)$.
At fixed $s,h,t$, \eqref{bounds} and Lemma~\ref{weak} bound its
liminf below by the positive part of the difference between $c_5Q$
and the weak bound. Take $c_1=c_2c_5^2$ and $C_0=C/c_5$, where
$C$ is the constant in Lemma~\ref{weak}. Integrate
\eqref{insert} on any subinterval of $[0,1]$ and use Fatou on
the nonnegative squares. The left side tends to the drop in $P$.
Absolute continuity now gives \eqref{chargeeq}, without exchanging
a derivative and a limit.
\end{proof}

\section{The cutoff and a single alternative}

We first bound profit, then exhibit one feasible set meeting the
quota. Fix $\delta>0$ small and let $s_L=\delta/(LM(L))$ for $L\ge1$.

\begin{lemma}\label{cutoff}
For $0<\delta\le\delta_0$ there is a bound $R<\infty$ such that for every $L\ge1$
\[
 tLQ(s,t)\le R\qquad(0<t\le1,\quad 0<s\le s_L).
\]
The constants $\delta_0>0$ and $R$ are uniform over subsequential
limits. They depend only on $D$ for the addition experiment and
only on $(D,\kappa)$ for restoration.
\end{lemma}
\begin{proof}
Set $h=sL\le\delta\le1$. Divide \eqref{chargeeq} by $s$ to bound
$-\partial_t Q$, using $h/s=L$ and $h\Psi(s/h)=sM(L)$.
Since $Q$ is nonincreasing in its second argument, on $[t/2,t]$
we can replace $Q(2s,\cdot)$ by its upper bound $Q(2s,t/2)$.
This makes the subtracted term constant. If $Q(s,t)$ exceeds this
threshold, its excess $y$ stays positive throughout the interval
and satisfies $-y'\ge c_1 L y^2$ almost everywhere. Integrating
$(1/y)'\ge c_1L$ gives $y(t)\le 2/(c_1Lt)$. In either case,
\[
 Q(s,t)\le C_1\{sM(L)+sL\Psi(Q(2s,t/2))+1/(Lt)\},
 \qquad C_1=\max(C_0,2/c_1).
\]
For $1\le L<2$ use $Q\le1$. Induct over doublings. Since
$2s\le s_{L/2}$ for $L\ge2$, the preceding scale gives
$Q(2s,t/2)\le 4R/(tL)$. Monotonicity of $\Psi$ and $M$ yields
\[
 \Psi(Q(2s,t/2))\le \frac{4R}{tL}M\left(\frac{tL}{4R}\right)
                       \le \frac{4R}{tL}M(L).
\]
Hence $tLQ(s,t)\le C_1(1+\delta+4R\delta)$. Take
$\delta_0=\min(1,1/(8C_1))$ and $R=\max(2,2C_1(1+\delta_0))$.
\end{proof}

\begin{lemma}\label{response}
In the addition experiment, for every sufficiently small fixed
$\delta>0$ depending only on $D$, there is $c_6=c_6(D,\delta)>0$
such that $Q(2s_L,1)\ge c_6/L$ for every $L\ge2$, uniformly over
subsequential limits.
\end{lemma}
\begin{proof}
Set $s=s_L$, $m=\lfloor L\rfloor$ and $Q_*=Q(2s,1)$. For $k\le m$
take the event of Lemma~\ref{cut} with $0<W_o-T<sk/2$.
The root belongs to $A$. Integrating its weight as in Section~3
gives limiting mass $v_k(1-e^{-sk/2})\as ksv_k$ since
$sm\le\delta\le1$. Exclude internal proposals, negligible at
fixed $L$, and hits on outside entrants. As in the proof of
Lemma~\ref{weak}, the latter cost at most $CkQ_*$ times this mass.

For each nonroot vertex require $z_i>sN_i$, where $N_i$ counts
its subtree. The rate-two density bound and the depth identity
give a relative loss at most $2sD_k$. Apart from a constant $s|A|$,
the bonus adds $s$ to loser weights and subtracts $s$ from winner
weights. The tree update in Lemma~\ref{local} is 1-Lipschitz in
each input. Induction bounds the shift at $i$ by $sN_i$, so all
nonroot gains stay positive.

Consider any plan keeping the root. Even if we ignore cross edges,
its rewarded value cannot exceed the best exterior value plus
that of the even depths, which still optimize the interior with
the root included. The odd depths fit that same best exterior:
we excluded hits on outside entrants, and vertices in $A_H$ have
no edges to $K$ or enforced proposals. Switching from even to odd
depths changes all $k$ decisions, so the net gain over the bound is
\[
 \underbrace{sk}_{\text{bonus}}-\underbrace{(W_o-T)}_{\text{weight lost}}
     > sk/2 > 0.
\]
Thus the actual optimizer drops the root. This tests one decision
of a single optimizer, without adding overlapping switches.

Sum the disjoint root events and average over roots. By
\eqref{bounds}, \eqref{size} and \eqref{depth},
\[
 2Q_*\ \ge\ \limsup_n q_n(s,1)\ \ge\ \liminf_n q_n(s,1)
 \ \ge\ c_7 s M(m)-C_2 s^2 m M(m)^2-C_2 s m M(m) Q_* .
\]
Here the two errors are the internal failures and the outside hits,
respectively. Since $smM(m)\le\delta$, take
$\delta\le\min(1,c_7/(2C_2))$. Then
$(2+C_2\delta)Q_*\ge c_7sM(m)/2\ge c_7\delta/(4L)$,
using $M(m)\ge(m/L)M(L)$ and $m/L\ge1/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{general}]
Work in each experiment separately, choosing its own constants.
For $L\ge4$ set $u=2s_L$. Since $u\le s_{L/2}$ and $2u\le s_{L/4}$,
Lemma~\ref{cutoff} gives $Q(u,1)\le2R/L$ and $Q(2u,1)\le4R/L$.

\emph{Lower bound.} Under \eqref{row} and \eqref{mix} use restoration,
choose $\delta$ by Lemma~\ref{cutoff} and take $L=8R/d$.
Then $Q(u,1)\le d/4$. By Lemma~\ref{local}, with high probability
$Z(u,1)\le ud/2$. At $t=1$ any plan changing a fraction $q\ge d$ loses at least
$uq-Z(u,1)\ge uq/2\ge ud/2$ per vertex.

\emph{Upper bound.} Under \eqref{row} alone use addition and choose
$\delta$ by Lemmas~\ref{cutoff} and~\ref{response}. Set $L=c_6/(4d)$,
so $Q(u,1)\ge4d$. Take $d$ small enough that $L\ge4$.
Let $q,r$ be the realized fraction changed and loss per vertex for
the winner at $u$. Testing this same winner at $2u$ and applying
Lemma~\ref{local} at both prices gives, with high probability,
\[
 2d\le Z(u,1)/u\le q\le Z(2u,1)/u\le16R/L,\qquad 0\le r\le uq .
\]
This plan meets the integer quota on the original graph. It exists
with high probability over the original instance alone, since
failure there implies failure for every proposal list.

In both cases $u\as d/M(1/d)$ since
$\min(1,a)M(L)\le M(aL)\le\max(1,a)M(L)$. By \eqref{size} and
the derivative of $2\lambda e^\lambda$ on $[1/2,1]$,
$1/M(1/d)\as 1-\lambda+\sqrt d\as 2e-c+\sqrt d$.
Replacing $c$ by $c_n$ changes this expression by a factor tending
to one at fixed $d$. The constants are uniform. Any subsequence
with failure probability bounded away from zero would have a
further subsequence as above, a contradiction.
\end{proof}

\section{What the tree alone misses}

In the homogeneous graph at mean degree $2e$, one close contest
can settle many decisions at once. For small $d$ the loss per project
has order $d^{5/2}$. At each fixed mean in $[\sqrt e,2e)$ the cost
is instead of order $d^2$.

What can one project's neighborhood tell us? Recall the two equal
groups in Section~1.1. In one network all conflicts fall within
groups; in the other they all cross between groups. Without group
labels the two networks look alike around a typical project in the
limit and give the same distribution of chain sizes.

Yet if all new projects come from one group in the second network,
they may displace projects in the other group but cannot conflict
with one another. No dashed edge can join them. This is where
the count of potential conflicts behind \eqref{insert} fails.
At limiting mean degree $2e$ the companion manuscript~\cite{Groups}
gives a $d^4$ law for this bipartite example. Our upper bound still applies:
a portfolio meeting the quota under stricter rules also works
under the original rules.

Could a weaker condition on conflicts replace \eqref{mix}?
In the homogeneous graph at $2e$, does the ratio to $d^{5/2}$
approach a constant?
How fast can the quota fraction shrink as the graph grows?

\subsection*{Assistance}
AI systems contributed substantially to the mathematics, writing
and checks. The proof uses no numerical evidence. The manuscript
has not undergone human peer review.

\end{document}